\documentclass[11pt]{article}
\usepackage[a4paper,margin=23.5mm,bottom=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,tikz,booktabs,array}
\definecolor{ink}{RGB}{20,51,81}
\definecolor{sea}{RGB}{0,105,106}
\definecolor{fire}{RGB}{166,61,20}
\usepackage[colorlinks,allcolors=sea,bookmarksnumbered=true,pdfauthor={Eren Ercan},pdftitle={Physical measures of high entropy in both time directions}]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}\newtheorem*{question}{Question}
\newcommand{\eps}{\varepsilon}\newcommand{\M}{\mathcal M}
\newcommand{\K}{\mathcal K}\newcommand{\U}{\mathcal U}

\newcommand{\la}{\lambda}\newcommand{\sig}{\sigma}
\newcommand{\diam}{\operatorname{diam}}\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Id}{\mathrm{id}}
\newcommand{\pr}[1]{\phantomsection\label{pr:#1}}
\newcommand{\lnk}[1]{\hyperref[#1]{\ref*{#1}}\quad\hyperref[pr:#1]{proof}}
\title{\vspace{-11mm}Physical measures of high entropy in both time directions}
\author{Eren Ercan\\[-1pt]\small\texttt{eren321@gmail.com}}\date{}
\begin{document}\maketitle
\vspace{-6mm}
\begin{abstract}\noindent
A smooth diffeomorphism of the sphere can have the same hyperbolic Bernoulli measure of arbitrarily large entropy as a physical measure in both time directions. Its two basins contain a common open disc. On the disc both singular value exponents vanish in both directions. Throughout a smooth neighbourhood, the area essential supremum of the upper Lyapunov exponent in either direction is arbitrarily small. This answers a question of Burguet.

We classify the joint limits of the paired observations $(f^i x,f^{-i}x)$ and the four singular value rates over a horseshoe in a smooth open set. Almost surely the two top rates are nonpositive and the sums are the integrals of the respective log Jacobians. For a residual set of maps every admissible tuple is observable on sets of positive area at every tolerance. After an arbitrarily small smooth perturbation any prescribed countable list of compact connected subsets of the admissible region occurs as the full limit sets on separate open discs. For prescribed orbits we prove more. A shrinking disc can track them in mean distance in both directions if and only if both upper mean log Jacobians are nonpositive, with the map and its derivative fixed on the horseshoe.

One disc can realize the entire region, with divergent time averages. Further arbitrarily small perturbations put the same disc in a sink basin forward and a source basin backward with any prescribed admissible joint limit to any precision. With both marginal time averages fixed, the product with the inverse can still exhibit historic behaviour on an open set with lower pointwise emergence order arbitrarily close to four. The residual positive-area question of Takens remains open.
\end{abstract}
{\small\tableofcontents}
\clearpage
\begin{table}[!t]\centering\small
\setlength{\tabcolsep}{3.4pt}\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}>{\raggedright}p{45mm}>{\raggedright}p{90mm}>{\raggedright\arraybackslash}p{21mm}@{}}
\toprule
\textbf{Hypotheses}&\textbf{Conclusion}&\textbf{Result}\\\midrule
Smooth sphere maps, $H,\eps>0$&
One physical measure in both directions with entropy $>H$. On a common disc all rates vanish. Nearby, both area upper exponents are $\le\eps$.&\lnk{ent}\\
The horseshoe of Lemma~\ref{tree}&
Arbitrary countable simultaneous prescriptions of forward and backward statistics, their coupling and all singular value rates on open discs.&\lnk{whole}\\
Two prescribed orbits on the horseshoe&
Tracking in mean distance if and only if both upper mean log Jacobians are nonpositive. Rate prescriptions obey \eqref{histcond}.&\lnk{track}\\
Generic map in the smooth open set&
Every admissible joint observation is a limit of the statistics of a sink and a source with overlapping basins, with their phases retained.&\lnk{gen}\\
Any of the constructed discs&
The full disc can be put in both periodic basins by further perturbation, with prescribed limiting statistics and rates.&\lnk{cl}\\
Negative mean log Jacobian, fixed forward empirical measure&
All directions can lack exponents while all time averages converge.&\lnk{vec}\\
Product with the inverse, both marginals fixed&
Historic behaviour of order arbitrarily close to four on an open set, with all four rates zero.&\lnk{couple}\\
\bottomrule
\end{tabular}
\caption{All perturbations in the main results can be made in $C^\infty$. The basin of a source refers to backward time.}
\end{table}
\section{Entropy and the two basins}
Fix a smooth probability area $m$ on a closed surface. Write
\[
 \mu_n(x)=\frac1n\sum_{i=0}^{n-1}\delta_{f^ix},\quad
 \chi_f(x)=\limsup_{n\to\infty}\frac1n\log\|D_xf^n\|,\quad
 \bar\chi(f)=\mathop{\rm ess\,sup}_{m}\chi_f .
\]
A measure $\mu$ is physical if its basin $\{x:\mu_n(x)\to\mu\}$ has positive area. It is physical-like if, for every neighbourhood of $\mu$, a positive area of points have an empirical limit in that neighbourhood. Burguet \cite[p.~8]{entq} asked whether every physical-like measure on a surface satisfies $h_\mu(f)\le\bar\chi(f)$, including for smooth diffeomorphisms.

\begin{theorem}\label{ent}
For every $H,\eps>0$ there is a nonempty open set $\U\subset\mathrm{Diff}^\infty(S^2)$ such that
\[
 \max\{\bar\chi(g),\bar\chi(g^{-1})\}\le\eps\qquad(g\in\U).
\]
Densely in $\U$ there is a hyperbolic Bernoulli measure $\mu$ with $h_\mu(g)>H$ physical in both directions. The common basin contains an open disc $D$ with $\diam g^n D\to0$ as $|n|\to\infty$. At every $x\in D$ both singular value rates of $D_xg^{\pm n}$ tend to zero. The same maps can have a second such shrinking disc with historic behaviour in both directions. Generically in $\U$ a common physical-like measure has entropy $>H$.
\end{theorem}
Here and throughout, generic means on a residual subset. A further smooth conjugacy can give the first disc area greater than $1-\eps$, retaining the bounds in a neighbourhood of the conjugate. This last choice need not stay in $\U$.

\clearpage
\begin{figure}[!t]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=latex]
\draw[fill=ink!4,draw=ink!25,rounded corners] (0,0) rectangle (15.8,6.88);
\node[ink,anchor=west] at (.26,6.42) {\bfseries One disc observed on either side of the central pass};
\draw[ink!40] (.45,6.07)--(15.35,6.07);
\foreach \y/\col/\nam/\sign in {4.95/sea/{f^{i+1}x}/-,3.55/fire/{f^{-i}x}/+}{
\node[anchor=east,\col] at (1.92,\y) {$\nam$};
\foreach \x/\wid in {2.18/3.03,5.58/3.94,9.89/5.05}{
\fill[\col!14] (\x,\y-.38) rectangle ++(\wid,.76);
\fill[\col!55] (\x,\y-.38) rectangle ++(.23,.76);
\fill[\col!55] (\x+\wid-.23,\y-.38) rectangle ++(.23,.76);
\draw[\col] (\x,\y-.38) rectangle ++(\wid,.76);
\fill[\col] (\x+\wid+.18,\y) circle (.081);
}
}
\foreach \y/\col/\a/\b/\c in {4.95/sea/02011/2101022/1201022102,3.55/fire/21200/1010122/0120200021}{
\node[\col] at (3.695,\y){\texttt{\a}};
\node[\col] at (7.55,\y){\texttt{\b}};
\node[\col] at (12.415,\y){\texttt{\c}};
}
\draw[ink,->] (2.18,5.71)--(15.23,5.71) node[above left=-1pt,font=\footnotesize] {time $i$};
\draw[ink!75,dashed] (5.395,3.15)--(5.395,5.36);
\draw[ink!75,dashed] (9.705,3.15)--(9.705,5.36);
\draw[ink] (5.87,2.97)--(5.87,2.8)--(9.23,2.8)--(9.23,2.97);
\node[ink] at (7.55,2.48) {paired symbols prescribe the joint law};
\draw[ink,->] (3.08,2.38)--(2.32,3.1);
\node[ink,anchor=west] at (.36,2.1) {leaf address};
\draw[ink,->] (13.48,2.41)--(15.10,3.36);
\node[ink] at (13.49,2.1) {one contact};
\draw[ink!40] (.45,1.77)--(15.35,1.77);
\node[sea] at (4,1.32) {\bfseries Value at the contact};
\node[fire] at (11.78,1.32) {\bfseries Derivative at the contact};
\node[ink] at (4,.75) {$F_j(Y_j)\longmapsto0$};
\node[ink] at (11.78,.75) {$F'_j(Y_j)\longmapsto T_j\,\partial_Y B_{j+1}$};
\node[ink,font=\footnotesize] at (4,.31) {lands in the next strip};
\node[ink,font=\footnotesize] at (11.78,.31) {sets the next height derivative};
\end{tikzpicture}
\caption{The two rows are read from left to right. Short end words place each fold near its own tangency. Almost all symbols are free, including the relative phase of the two rows. The dots mark visits to distinct contacts. The two changes below the diagram are made at the same visit. The words are illustrative.}\label{fig}
\end{figure}
The distinction in Theorem~\ref{ent} concerns the base point of the derivative. A typical point \emph{of the measure} has one positive and one negative exponent. Points of positive area can sample the same distribution while a sparse sequence of tangencies changes the growth of every tangent vector. Even the time spent near these contacts tends to zero as a fraction of the observation time.

Kiriki and Soma \cite{KS} constructed wandering domains exhibiting historic behaviour in Newhouse domains. Berger and Biebler \cite{BB} obtained high emergence, including in real analytic families. Kiriki, Li, Nakano, Soma and Vargas \cite{KLNSV} proved robust strong pluripotency for a whole horseshoe in finite differentiability. Kiriki, Li, Nakano and Soma \cite{KLNS} obtained failure of Lyapunov convergence on a cone. We adjust the value and first derivative of the landing height independently at a sequence of separated tangencies. The construction prescribes the entire limiting joint law and both spectra, including the case when neither time direction has any net exponential contraction.

\section{The full set of joint observations}
Let $\Lambda$ be a full horseshoe of a smooth surface diffeomorphism $f$. For $s\in\{+,-\}$ put $f_+=f$, $f_-=f^{-1}$. Write $\alpha_{s,n}\ge\beta_{s,n}$ for the ordered logarithms of the singular values of $D_x f_s^n$ divided by $n$. We observe
\[
 Z_n(x)=\left(\frac1n\sum_{i=0}^{n-1}\delta_{(f^ix,f^{-i}x)},
               (\alpha_{s,n},\beta_{s,n})_{s=+,-}\right).
\]
Write $V(x)$ for its cluster set. The marginal of a probability $\nu$ on $\Lambda^2$ in coordinate $s$ is $\nu_s$. Define
\begin{align}
 J_s(\nu)&=\int\log|\det Df_s|\,d\nu_s,\nonumber\\[-2pt]
 \K&=\left\{\big(\nu,(\ell_s,J_s(\nu)-\ell_s)_s\big):
  \ \nu\in\M_{f\times f^{-1}}(\Lambda^2),\quad J_s(\nu)/2\le\ell_s\le0
       \text{ for both }s\right\}. \label{K}
\end{align}
Here $\M$ denotes invariant probabilities. The log Jacobians refer to the same smooth area as above. Their integrals are unchanged by a smooth change of area. The set $\K$ is compact and convex. In particular a common marginal must have mean log Jacobian zero.

\begin{theorem}\label{whole}
For every smooth surface diffeomorphism and horseshoe, almost surely every member of $V(x)$ whose probability is supported on $\Lambda^2$ belongs to $\K$. If all members are so supported, $V(x)$ is a nonempty compact connected subset of $\K$.

In the open set of Theorem~\ref{ent} there is a continued full horseshoe $\Lambda$ with the following converse at every $f$. Given any finite or countable list of nonempty compact connected subsets $C_h$ of $\K$, there are arbitrarily small smooth perturbations $g$ leaving the horseshoe and its derivative unchanged, and pairwise disjoint open discs $D_h$, such that
\[
 V_g(x)=C_h\quad (x\in D_h),\qquad \diam g^nD_h\longrightarrow0
                     \quad (|n|\to\infty).
\]
All the iterates of all these discs are disjoint. In each direction the orbit accumulates on the whole horseshoe. The same prescription holds simultaneously for every fixed number of Ces\`aro iterations of $Z_n$, and for the probability coordinate under logarithmic and finitely iterated logarithmic averaging of the paired orbit. The corresponding differences from ordinary averages tend to zero uniformly on each disc.
\end{theorem}

\noindent
In particular one may prescribe $\K$ itself on one disc. Projecting gives all invariant measures of nonpositive mean log Jacobian in forward time, with every allowed pair of rates. Indeed one takes the product with a fixed negative-Jacobian measure for the inverse. Customary one-sided prescriptions follow by this same embedding.

\begin{proof}[Proof of necessity]
Successive distances tend to zero, also for singular rates by the uniform one-step bounds on the derivative and its inverse. This gives connectedness. The probability limit is invariant by telescoping. The determinant fixes the sum. In either direction, by Burguet \cite[Theorem~1]{B}, almost every point with positive upper exponent converges in empirical measure to an ergodic SRB measure. Such a measure cannot be supported on a horseshoe, whose local unstable sections have zero length. Indeed there are open gaps in these sections, with a fixed proportion removed in a bounded number of refinements by the finite Markov structure and bounded distortion. This rules out a positive top rate. The converse follows from the history theorem in Sections~\ref{words}--\ref{rates} using the geometry of Sections~\ref{geometry}--\ref{contacts}.
\end{proof}

Call a tuple \emph{observable} if every neighbourhood meets $V(x)$ on a positive area of points, with the area allowed to depend on the neighbourhood. We keep the relative time origin in both orbits, including for periodic orbits.

\begin{theorem}\label{gen}
For a residual subset of $\U$, the observable tuples with probability supported on $\Lambda^2$ are precisely $\K$. Each is the limit of tuples from intersections of the basin of a sink and the backward basin of a source. The periods can be taken equal and arbitrarily large. On each such intersection one takes the open part with specified asymptotic phases.
\end{theorem}

\begin{theorem}\label{cl}
The discs in Theorem~\ref{whole} can be chosen so that, for any prescribed tuple of $\K$ per disc, a sequence of smooth maps tending to $g$ realizes these approximations on the same discs. For each fixed disc, eventually the whole disc lies in an intersection as in Theorem~\ref{gen}, with one choice of phases. The periodic statistics and rates tend to the prescribed tuple. Each finite capture persists on an open neighbourhood of the perturbed map.
\end{theorem}

This distinction is important in Takens' problem \cite{Takens}. On a disc where $V_g(x)=\K$ one can force any finite number of large oscillations before capture, by preserving a long enough prefix. The areas of the initial discs in Theorem~\ref{whole} depend on the size of the perturbation. Section~\ref{persist} returns to the order of these quantifiers.

\begin{corollary}\label{vec}
Densely in $\U$, on a common open disc, time averages of every continuous function converge in both directions, while in each direction the Lyapunov exponent fails to exist for \emph{every} nonzero tangent vector at every point of the disc.
\end{corollary}

\begin{proof}\pr{vec}
Choose fixed marginals of strictly negative $J_s$ for their respective maps, take their product and let each $\ell_s$ vary from $J_s/2$ to zero. In Section~\ref{rates} we prove that in each direction one line follows the lesser singular rate to $o(1)$, and every other vector follows the greater rate to $o(1)$. Both rates oscillate.
\end{proof}

\section{An open set with small area exponents}\label{geometry}
The display immediately preceding the question in \cite[p.~8]{entq} also compares the supremum of exponents of physical measures with the area essential supremum. Our examples violate this last comparison. The entropy formula for SRB measures remains consistent with them, since the Bernoulli measures here have singular unstable conditionals. We give the global construction because a bound in one basin alone would leave the area essential supremum undetermined. Fix an odd integer $k\ge3$ with $\log k>H$. Use a square $[0,1]^2$ in the plane. On the $k$ horizontal strips of heights $1/\sig$ with lower edges $b_i=i(1-1/\sig)/(k-1)$, $0\le i<k$, use the map
\begin{equation}\label{strips}
 (x,y)\longmapsto
 \begin{cases}
 (a_i+\la_i x,\ \sig(y-b_i)),&i\text{ even},\\
 (a_i-\la_i x,\ 1-\sig(y-b_i)),&i\text{ odd}.
 \end{cases}
\end{equation}
Take $\sig>k$ close to $k$ and $\la_i=\sig^{-1}\exp(\delta_i)$ with
\[
 \sum_i\delta_i=0,\qquad
 \min_i\delta_i<0<\max_i\delta_i,\qquad \max_i\la_i<1/k .
\]
The closed horizontal image intervals of lengths $\la_i$ run in order from left to right with equal gaps, outer endpoints 0 and 1. This specifies $a_i$. Extend the affine formulas a little across all edges. The maximal set following the strips in both directions is the full horseshoe $\Lambda_0$. Its uniform Bernoulli probability has mean log Jacobian zero.

In the input gap between strips 1 and 2 let $y_*$ be an interior height, and take $x_*$ in the corresponding gap of horizontal image intervals. On a small rectangle $Q$ around $(0,y_*)$ put
\begin{equation}\label{bend}
 (X,Z)=(x_*+d(y-y_*),\ -c x-(y-y_*)^2),\qquad c,d>0 .
\end{equation}
This is the tip of a bend below the square. The unstable leaf $x=0$ touches the stable leaf $y=0$ after the bend. Its image lies in an abscissa gap. The supports of all later changes lie in this input gap, or, for inverse changes, in its image. In particular they avoid all the strips in the corresponding time direction.

\begin{lemma}\label{sphere}
The formulas extend to a smooth sphere diffeomorphism $f_0$ for which every recurrent point outside $\Lambda_0$ is a sink or source.
\end{lemma}
\begin{proof}
Take a rectangle $[-\rho,1+\rho]\times[-B,1+B]$ with $B$ large, and round the corners. Use $\rho$ so small that the extended image intervals are still disjoint. We describe an orientation preserving embedding of the resulting disc into its interior.

Join successive vertical strokes alternately above and below the square, starting above, in the order of the image intervals. On the bottom join from 1 to 2 use a simple arc rising once to height zero as in \eqref{bend} at $x=0$, with both neighbouring pieces strictly below zero. All joins can be made in the space from the first to the second stroke of that join, with small open margins on either side. On the same side of the square these spaces are disjoint. The first and last strokes continue outwards below and above, respectively.

Here are details for thickening the arcs. First continue each affine stroke a short distance vertically, then decrease the width smoothly to an arbitrarily small positive number while the height is still strictly monotone. This is an embedding since the horizontal fibres are at distinct heights, and they remain in the extended image interval. At a turn use a simple regular centre curve $\gamma(y)$ for $x=0$ with straight end collars. Thicken it by $x v(y)$ with $\det(v,\gamma')>0$, taking $v$ horizontal on the collars and vertical downward on the central part of \eqref{bend}. Such fields interpolate in a convex half-plane. A sufficiently small common width gives an embedding by tubular coordinates and compactness, also across the straight collars. The parametrizations can have the prescribed speeds on small collars by smooth increasing reparametrization. Choose $c$ small in this step. Away from the tip and straight collars take the width smaller than the clearance from the square. At the tip, $x\ge0$ gives $Z\le0$. The joins can be taken with positive output abscissa for $x\ge0$ except on the first straight stroke, by starting the first turn to the right. On that turn a negative output abscissa, if any, has height above 1 and escapes in any case.

On the two exterior half strips $y<0$ and $y>1$ continue the first and last affine formulas by increasing height maps into the same half strips, independent of $x$, with one attracting fixed height each. For example below zero continue $\sig y$ by lowering the positive slope smoothly to a constant less than one and then keeping it there. Take $B$ large. These outer strokes stay in the first and last image intervals, clear of the turns on their respective sides. The horizontal direction contracts to the outer fixed abscissa. The image is strictly internal, so rounding small corners is harmless.

For clarity, extend over the exterior by annulus coordinates. On the closed annulus between the disc and its image take coordinates $(t,u)\in[0,1]\times S^1$ from the outer to the inner boundary. Prescribe the inner collar by applying the embedding to the outer collar with $t$ increased by one. The collars extend over the annulus by the smooth annulus theorem and isotopy of orientation preserving circle parametrizations. Continue $t<0$ outside the disc, with radial coordinate $e^{-t}$ up to a constant near infinity. Translation $t\mapsto t+1$ outside the disc matches the embedding smoothly and makes infinity a source.

A recurrent orbit away from these fixed points must remain at heights in $[0,1]$. While in the strips a negative abscissa either becomes positive or is multiplied by $\la_0$ on strip zero. In a gap any return to the square has positive output abscissa. Thus a negative abscissa cannot recur. The same conclusion holds above abscissa 1 by the outermost stroke. For $0\le x\le1$ the only additional contact with the square lands at $(x_*,0)$ and tends to the fixed point $(0,0)$. This proves the assertion.
\end{proof}

\begin{lemma}\label{small}
In a smooth neighbourhood of $f_0$ both essential suprema in Theorem~\ref{ent} are at most $\eps$.
\end{lemma}
\begin{proof}
For either time direction every ergodic measure of positive entropy at $f_0$ lives on the horseshoe by recurrence. There $h\le\log k$, whereas the positive exponent is at least $\min(\log\sig,-\log\max_i\la_i)>\log k$ in either direction. In particular no positive-exponent ergodic component has entropy divided by positive exponent equal to one.

Otherwise, after taking inverses if needed, take $g_j\to f_0$ smoothly with $\bar\chi(g_j)>\eps$. Burguet \cite[Theorem~1]{B} gives ergodic SRB measures of positive exponent exceeding $\eps$. Their entropies equal these exponents by the entropy formula. Pass to a weak limit and a converging sequence of entropies, which are bounded by the uniform derivative bound. By Buzzi, Crovisier and Sarig \cite[Corollary~1.6]{BCS}, some ergodic component of the limit has positive exponent and entropy divided by it at least one. This contradicts the strict bound.
\end{proof}

\section{Separated tangencies in a smooth open set}\label{contacts}
We need an unlimited sequence of tangencies whose mutual distances are controlled before choosing the lengths of the intervening words. We give the estimates, including their stability under perturbation.

Use slightly enlarged interval coordinates in the square. On each strip, solve for the outgoing abscissa and incoming height as functions of the incoming abscissa and outgoing height. In these coordinates a word $w$ of length $n$ has the form
\begin{equation}\label{mixed}
 f^n(a,B_w(a,Y))=(A_w(a,Y),Y).
\end{equation}
These charts exist for all nearby maps on fixed slightly enlarged intervals. Indeed the one-letter formulas map the enlarged intervals strictly inside themselves in the contracted variables. Both row sums of absolute first derivatives are less than a fixed $\theta<1$. The internal abscissas and heights are the unique fixed point of the simultaneous one-letter equations with $a,Y$ fixed. This also applies to the inverse after exchanging coordinates.

\begin{lemma}\label{mix}
The functions in \eqref{mixed} have uniformly bounded second derivatives. Put $s=\log\|Df|E^s\|$, $u=\log\|Df|E^u\|$ on the horseshoe. For any two-sided extension $z$ of $w$, beginning at time zero,
\begin{equation}\label{width}
 \log|A_{w,a}|=\sum_{i<n}s(f^iz)+O(1),\qquad
 \log|B_{w,Y}|=-\sum_{i<n}u(f^iz)+O(1).
\end{equation}
The vertical graph at exit for fixed $a$ differs in $C^1$ by $O(\theta_1^l)$ from any unstable leaf sharing the last $l$ symbols. The horizontal entry graph satisfies the corresponding estimate for the first $l$ symbols and a stable leaf, with some $\theta_1<1$.
\end{lemma}
\begin{proof}
The differentiated internal system has inverse given by a Neumann series with row sums bounded by $(1-\theta)^{-1}$. Its entries at distance $j$ in time are $O(\theta^j)$ since the first $j$ terms cannot connect them. Differentiating twice now gives the uniform bound. In particular two solutions differ at time $i$ by $O(\theta^i+\theta^{n-i})$. Applying the same argument on a common end word gives the graph estimate in $C^0$, then in $C^1$ by interpolation, using a slightly smaller interval. Infinite leaves are limits of these graphs. Derivatives through order three are bounded the same way for maps near \eqref{strips} in $C^3$.

For a variation of $Y$ at fixed $a$, follow the initially vertical tangent in the unstable cone. The reciprocal vertical expansion is $|B_{w,Y}|$. Its direction differs from the coded unstable direction by a summable error, since at each step the slope map contracts and the error in base point is $O(\theta^i+\theta^{n-i})$. Projection at the ends costs bounded factors. The inverse argument at fixed $Y$ gives $|A_{w,a}|$. This proves \eqref{width}. The same contraction of slopes and exponential agreement on two-sided windows give exponentially small variations of $s,u$ on such windows.
\end{proof}

\begin{lemma}\label{tree}
One can choose the gaps in \eqref{strips} and a smooth open set $\U$ in the neighbourhood of Lemma~\ref{small} so that for every $f\in\U$ there are tangencies $e_i$ in $Q$, $i\ge1$, between the images of local unstable leaves and local stable leaves. Balls about $e_i$ of radii $e^{-C i}$ are pairwise disjoint, as are their images. The respective local past and future addresses stay in the unmodified strips. Each sign of the mean log Jacobian is realized by a fixed point.
\end{lemma}

\begin{proof}
Label the unstable leaves $x=U_p(y)$ by $p=U_p(y_*)$ and stable leaves $y=S_q(x)$ by $q=S_q(x_*)$. At the affine map these parameters run through two Cantor sets with first generation ratios $\la_i$ and $1/\sig$. We first record why all cylinder hulls of the two parameter sets have the following estimates after a small perturbation. Their children have lengths at least $a$ times the parent length, with $a>0$ depending only on $k$, and the sum of gap lengths is at most $\eta$ times the parent length. We can prescribe $\eta>0$ as small as needed by first taking the affine ratios near $1/k$.

For details, denote $C^3$ distance on the strips from the affine branches by $\delta$. The graphs have slope and curvature $O(\delta)$ by differentiating the contraction equations. For two unstable graphs entering the same branch let $\Delta(y)$ be their positive horizontal separation. Interpolate the graphs by $U_t=U_0+t(U_1-U_0)$. At fixed output height $Y$, write $y_t=B(U_t(y_t),Y)$ with $A,B$ the one-letter maps. Differentiation in $t$ gives the outgoing separation
\[
 \widetilde\Delta(Y)=\int_0^1
 \left|\frac{A_a(U_t(y_t),Y)}{1-U'_t(y_t)B_a(U_t(y_t),Y)}\right|
             \Delta(y_t)\,dt .
\]
The absolute derivative of $y_t$ in $Y$ is bounded by $\theta'<1$. The logarithmic derivative of the coefficient in $Y$ is $O(\delta)$, uniformly for fixed $k$. At the first unequal symbols the graphs are separated by a fixed gap, so the log separation has Lipschitz constant $O(\delta)$, with a constant allowed to depend on the chosen gaps. Iteration bounds this constant by a geometric sum, giving
\begin{equation}\label{sep}
 U_{p'}(y)-U_p(y)=(p'-p)(1+O(\delta))
\end{equation}
uniformly, and the same for stable leaves.

For a whole common word apply the interpolation once with $A_w,B_w$. The coefficient multiplying the original separation varies by a factor $1+O(\delta)$ over the input abscissas at fixed $Y$. Indeed the derivative $A_{w,a}$ is a product of horizontal factors along the inverse horizontal curves as in Lemma~\ref{mix}. More explicitly, for the suffix after letter $i$ let $L$ be its incoming height graph at fixed final height. The single horizontal factor is $A_a/(1-A_Y L')$, obtained by solving $x'=A(x,L(x'))$. Its log modulus has Lipschitz constant $O(\delta)$ by the slope and curvature estimates. At step $i$ the dependence on the initial abscissa is $O(\theta^i)$. Summing proves the claimed factor bound. The denominator in the interpolation differs from 1 by $O(\delta)$. Thus every relative child and gap length differs from its first generation ratio by a factor $1+O(\delta)$, by \eqref{sep}. The first generation ratios are continuous. This proves the cylinder estimates in both directions.

Raise the bend by a small constant $\tau>0$ on a smaller rectangle, with a fixed cutoff. This can be done within Lemma~\ref{small}. For the perturbed map let
\[
 G(p,q)=\max_{|y-y_*|\le b}
   \{Z(U_p(y),y)-S_q(X(U_p(y),y))\},
\]
using a small fixed $b>0$. In small parameter intervals near zero the maximum is interior and strictly quadratic by $C^2$ closeness. At the raised affine model $G=\tau-cp-q$. By \eqref{sep} the negative difference quotients of $G$ in the two variables are uniformly as close to $c$ and 1 as desired. Indeed the corresponding bounds hold at every $y$ before taking the maximum. Interpolate $G$ linearly across parameter gaps in each variable, extending by the affine slopes at the outside edges if necessary. The zero graph $q=\phi(p)$ is decreasing with absolute difference quotients between $c/2$ and $2c$.

At the affine model take small initial cylinders at zero in both parameter sets. Stop subdividing each when its length, measured in $cp$ or $q$, first drops below a common small threshold. Choose $\tau$ to align their midpoints after reflection. This fixes the order of choices: the gaps first, the size of the raise second, and the final neighbourhood last. The two cylinder hulls in $\phi(p)$ and $q$ now have comparable lengths and overlap in at least half the shorter length, also in a sufficiently small open neighbourhood. Their descendants retain the cylinder bounds, decreasing $a$ and increasing $\eta$ by fixed factors as necessary. We may take $0<a<1/10$.

Here is a direct branching argument. Suppose two hulls have length ratio between $a$ and $1/a$, and overlap in an interval of length $L$ at least $\gamma=a/12$ times the shorter length. Stop both subdivisions just below length $L/100$. Every stopped interval has length between $aL/100$ and $L/100$. The number of subdivision levels is bounded in terms of $a$ since children have relative length at most $1-a$. The total omitted length from the two parents is at most $C(a)\eta L<L/100$ by our initial choice of gaps. In each outer quarter of the overlap, the two stopped families therefore cover in common at least $L/5$. At most $200/a+4$ overlapping pieces occur there, by counting endpoints of the two disjoint families. One intersection has length at least $aL/1100$, which exceeds $\gamma L/100$ and suffices for the next step. The two choices are separated by at least $L/3$ even allowing for their full stopped intervals.

Iterate, always retaining one child for continuation and choosing a point of infinite descent in the other. The overlap shrinks at most by a fixed factor from below. The resulting parameter pairs solve $G=0$ on the Cantor sets and have separations at least exponential in the earlier index. The physical tips have the same lower bound up to constants by \eqref{sep} and the bounded slopes. This gives the disjoint balls on increasing $C$. The sign condition persists from \eqref{strips}. All bounds used above concern open conditions on finitely many derivatives.
\end{proof}

\section{Tracking a prescribed history}\label{words}
The next result works before taking empirical limits. It also permits long intervals of positive area growth. Write $j_s(x)=\log|\det D_x f_s|$ and take $\chi=\log k$. In the square use the Euclidean metric and area, extending them smoothly. A change of metric costs bounded endpoint errors for true orbits.

\begin{theorem}\label{track}
Let $f\in\U$. In each time direction give a sequence $x_{s,i}\in\Lambda$ and numbers $0\le e_{s,i}\le\chi/8$, $i\ge0$. Put
\[
 L_{s,n}^{\pm}=\frac1n\sum_{i<n}\left(\frac12j_s(x_{s,i})\pm e_{s,i}\right).
\]
The necessary and sufficient conditions for the following realization are, in each direction,
\begin{equation}\label{histcond}
 \frac1n\sum_{i<n}\dist(f_s x_{s,i},x_{s,i+1})\longrightarrow0,
 \qquad \limsup_n L_{s,n}^+\le0 .
\end{equation}
After an arbitrarily small smooth perturbation $g$ agreeing to first order on $\Lambda$ there is an open disc $D$ with
\[
 \frac1n\sum_{i<n}\sup_{x\in D}\dist(g_s^i x,x_{s,i})\longrightarrow0,\qquad
 (\alpha_{s,n}^g(x),\beta_{s,n}^g(x))=(L_{s,n}^+,L_{s,n}^-)+o(1)
\]
uniformly there. Countably many pairs of sequences can be realized simultaneously with disjoint wandering discs as in Theorem~\ref{whole}, including the vector assertion used in Corollary~\ref{vec}. Theorem~\ref{cl} holds for these discs as well.
\end{theorem}

For true orbits, taking $e_{s,i}=0$ gives a criterion for tracking alone. Indeed almost everywhere $\limsup_n n^{-1}\log|\det Dg_s^n|\le0$ by change of variables and Borel--Cantelli, so the condition on the mean determinant is necessary even with no prescribed rates. For a uniformly dissipative full horseshoe the forward condition holds for every itinerary. The same one-sided construction, with all the $\delta_i$ in \eqref{strips} negative and small, gives strong pluripotency in the sense of \cite[Definition~2.2]{KLNSV} in the smooth topology. In that case start the first forward word in an open rectangle and omit the backward row.

\begin{proof}[Necessity in Theorem~\ref{track}]
The first condition follows by the triangle inequality and the Lipschitz bound on $g_s$. Tracking puts all empirical limits on $\Lambda$. Necessity in Theorem~\ref{whole} rules out a positive upper rate on the disc.
\end{proof}

\pr{track}
Fix $f\in\U$. Work in the coordinates of \eqref{mixed} for each direction, switching $x,y$ for the inverse. The inverse contacts are the images of the forward ones. Assign disjoint indices of Lemma~\ref{tree} to the two directions. An inverse perturbation is supported in the image of a reserved neighbourhood and then inverted there. The neighbourhood and its image still correspond as sets. Thus the two rows can be modified independently.
\subsection*{Cumulative contraction}
Suppress $s$ in calculations for one row. Change each approximate history first to an orbit on the full shift. Use the present symbol of each $x_i$ as the itinerary. For every fixed window length $l$, the symbols agree on the window about $i$ with those of $x_i$ outside a set of times of density zero. Indeed the finitely many steps there have uniformly small errors apart from a zero-density set, and distinct central-symbol compact sets have positive separation. Use uniform continuity of the inverse as well. Increasing $l$ proves agreement in mean distance, so all required averages change by $o(1)$. We use the two rows starting at times $1$ forward and $0$ backward as in Figure~\ref{fig}, shifting the given arrays accordingly.

Write $s_i,u_i$ for the stable and unstable log factors of the coded orbit in the present direction. We can and do take
\[
 0.95\chi\le -s_i,u_i\le1.05\chi
\]
by the initial choice of the affine map and the neighbourhood. The difference between $\sum_{i<n}(s_i+u_i)$ and the corresponding log determinant is bounded by the angle coboundary. Thus $a_i=s_i+u_i+2e_i$ has partial sums $S_n$ with $\limsup S_n/n\le0$. We give a sparse modification of symbols and set $e_i$ to zero on the modified positions so the new sequence has
\begin{equation}\label{strict}
 \widetilde S_n\le-c n\eta_N \qquad(N\le n<2N,\ N\text{ dyadic and large}),
\end{equation}
where $\eta_N\downarrow0$ no faster than $(\log N)^{-1/4}$. This reserve of contraction will absorb all errors in multiplying the matrices.

In each row choose a fixed symbol with log determinant $-b_s<0$, and put $b=\min b_s$. Choose $\eta_N$ decreasing weakly on dyadic scales, tending to zero, dominating $(\log N)^{-1/4}$ and the square roots of $\sup_{l\ge N}(S_l/l)^+$ in both directions for large $N$. Require $\eta_{2N}\ge(1-\tau)\eta_N$ for a small fixed $\tau>0$. Taking successive maxima of the required bound and $(1-\tau)$ times the preceding choice achieves this, ignoring a finite initial segment.

Divide $[N,2N)$ into consecutive pieces of length $\lfloor\sqrt N\rfloor$ and a possible remainder. On a proportion $\eta_N$ in the following sense replace whole pieces by the fixed symbol. The change has the effect, up to $O(N^{7/8})$ on \emph{every} initial portion of the interval, of replacing $a_i$ by $(1-\eta_N)a_i-b_s\eta_N$. To see this, select pieces independently with probability $\eta_N$. Before correcting the ends, each piece contributes its old sum or its length times $-b_s$. The sum of variances is $O(N^{3/2})$. The maximal inequality for independent centred sums bounds the probability of an error above $N^{7/8}$ by $O(N^{-1/4})$. Apply the same estimate to the number of selected positions. Partial pieces cost $O(\sqrt N)$. Fix successful choices in each interval. The new coded orbit differs in the sums of the potentials from this calculation by $O(1)$ per piece, by exponential variation from both ends. The edited positions have density zero.

For clarity, summing the weighted old increments through $n$ gives $(1-\eta_N)S_n$ minus the sum of the increases of $1-\eta$ at previous dyadic boundaries $M\le N$ times $S_M$, up to a fixed initial constant. Their total absolute cost is at most
\[
 C\tau\sum_{M\le N,\ M\ {\rm dyadic}} M\eta_{M/2}
 \le C'\tau N\eta_N ,
\]
with $C'$ uniform for $\tau\le1/4$. The terminal positive part is at most $n\eta_N^2$. The negative contribution is at least $b n\eta_N-O(1)$ in modulus. Taking $\tau$ small proves \eqref{strict}. Density-zero changes of the symbols change the reference positions by $o(1)$ in mean by the window argument.

\subsection*{Choosing a common scale for the two rows}
Even when the cumulative bound is strong, neighbouring blocks may expand by very different amounts. We choose their lengths \emph{after} both histories are given.

\begin{lemma}\label{blocks}
For a bounded vector sequence on a dyadic interval of length $N$ there is a dyadic length $l$ between $N^{7/10}$ and $N^{17/20}$ such that the consecutive length-$l$ block sums $v_i$ satisfy
\[
 \sum_i |v_{i+1}-v_i|\le C N/\sqrt{\log N}.
\]
The constant depends only on the bound and the dimension.
\end{lemma}
\begin{proof}
Let $E_l$ be averaging on the aligned blocks of length $l$ and let $\Delta_l=E_l-E_{2l}$. With cyclic translation $U_l$ by $l$, a sequence constant on intervals of length $2^h l$ satisfies $\|(1-U_l)v\|_2\le2\,2^{-h/2}\|v\|_2$, by counting the entries at boundaries. Write $E_l v$ as its constant mean plus $\sum_{h\ge0}\Delta_{2^hl}v$ up to the largest scale. The triangle inequality in the square sum over scales and orthogonality of the differences give
\[
 \sum_l\|(1-U_l)E_l v\|_2^2
 \le \Big(\sum_{h\ge0}2\,2^{-h/2}\Big)^2\|v\|_2^2 .
\]
One of the indicated scales therefore costs $O(N/\log N)$ in square norm. Apply Cauchy--Schwarz over positions.
\end{proof}

Apply the lemma to the four edited potential sequences together in each dyadic interval. To keep consecutive lengths within a factor two, subdivide the first block in lengths $l_0,l_0,2l_0,\ldots,l/2$, with $l_0$ the smallest eligible dyadic length, and reverse these subdivisions at the last block. Leave them alone if $l=l_0$. This adds $O(N^{17/20})$ to the cost, including joins between intervals. Start at an arbitrarily large dyadic scale $N_0$, copying its partition to $[0,N_0)$, where the target words may be chosen arbitrarily. This changes only a finite prefix.

Each block is one stay of length $n_j$ followed by one contact, so $n_j+1$ is its length. Use one contact per row per block and a central contact per disc. For the $h$th disc take $N_0$ at least $(h+N_*)^4$, with $N_*$ large. Number contacts by increasing $h+j$, taking $j=0$ for the centre and using only even indices in Lemma~\ref{tree}. By scale $N$ there have been $O(N^{3/10})$ blocks in this row. Hence the index at that scale is $O(N^{3/5})$ and available radii are at least $\exp(-C N^{3/5})$, using scale $N_0$ for the initial prefix. Use smaller fixed multiples of these radii.

Prescribe the first and last $m_j=\lfloor N^{13/20}\rfloor$ letters of each stay by the infinite addresses of the preceding and current contact. Insert also every paired word of a slowly increasing length in $O(m_j)$ positions to ensure accumulation on the whole horseshoe. Elsewhere use the edited symbols at their original times. The overwritten positions have total count $O(N^{19/20})$ per scale. By Lemma~\ref{mix} this also bounds the errors in sums of potentials, including the omitted contact times. Every point following these words tracks in the stated mean, by agreement on each fixed window outside a set of density zero and the two-end contraction estimates.

\section{Prescribing the derivatives on open discs}\label{rates}
Write $A_j,B_j$ for the word maps, $W_j=\sup|A_{j,a}|$, $H_j=\inf|B_{j,Y}|$ and $D_j^*=\log(W_j/H_{j+1})$. Let $E_j$ be the sum of the edited $e_i$ in the full time block. Put
\begin{equation}\label{T}
 \log T_j=\tfrac12\max(D_j^*,D_{j+1}^*)+E_j+\sqrt{n_j}.
\end{equation}
These factors may exceed one. For some $c_0>0$ they satisfy
\begin{equation}\label{margin}
 \frac{W_j}{H_{j+1}T_{j-1}T_j}\le e^{-c_0\sqrt{n_j}},\quad
 W_j/T_{j-1}\le e^{-c_0 n_j},\quad H_{j+1}T_j\le e^{-c_0 n_j}
\end{equation}
for $j\ge2$. In the first inequality both maxima pay for $D_j^*$. For the others use the factor-two bound with the $O(1)$ rounding. In units $\chi n_{j+1}$ the larger of $D_j^*,D_{j+1}^*$ is at most $\max(1.05-0.95/2,2.10-0.95)+o(1)=1.15+o(1)$, and $E_j$ costs at most $1/4+o(1)$. Thus $\log T_j/(\chi n_{j+1})\le0.825+o(1)$. Also $\log T_{j-1}/(\chi n_j)\ge(-2.10+0.95)/2+o(1)$. Take $T_0=\exp(\chi n_1)$ to enforce the first two inequalities at the first step as well. This is just a fixed initial coordinate change.

For $P_p=\sum_{j\le p}(n_j+1)$ and $N\le P_p<2N$, \eqref{width} and Lemma~\ref{blocks} give
\begin{equation}\label{reserve}
 2\sum_{j\le p}\log T_j
   =\widetilde S_{P_p}+O(N/\sqrt{\log N}+N^{19/20})+O_{N_0}(1).
\end{equation}
Indeed in $\sum D_j^*$ the unstable sums shift one block, costing just the end blocks. The extra cost for the maxima is bounded by the total variation of the stable and unstable block sums plus the address errors. The sum of square roots is smaller than the displayed error. Earlier dyadic scales sum geometrically with these bounds. By \eqref{strict}, the right side is $\le-c' N\eta_N$ eventually. Since the edits also cost $o(P_p)$, the same identity with $o(P_p)$ error holds for the original $S_{P_p}$.

\subsection*{Centres and changes to the map}
At the middle tip $e=(p,y)$ let $f(e)=(a,b)$. Start the forward word with abscissa $a$ and the backward word with inverse abscissa $y$. In each row let $Y_j$ be the height at its designated departure tip. Given the entry abscissa $a_j$ of word $j$, define recursively
\[
 p_j=(A_j(a_j,Y_j),Y_j),\qquad a_{j+1}=X(p_j)
\]
where $(X,Z)$ is the map at this departure, in the row's own coordinates. Lemma~\ref{mix} places $p_j$ within $O(e^{-\kappa m_j})$ of the tip for a fixed $\kappa>0$. The middle map needs to send
\[
 \big(B^-_1(y,Y^-_1),y\big)
 \quad\text{to}\quad \big(a,B^+_1(a,Y^+_1)\big).
\]
The superscripts identify the rows. Both points are exponentially close in $m_1$ to $e,f(e)$ respectively. A constant translation on the central core, with cutoff, achieves this.

Define at the other contacts
\[
 P_j(Y)=(A_j(a_j,Y),Y),\quad
 F_j(Y)=Z(P_j(Y))-B_{j+1}(X(P_j(Y)),Y_{j+1}).
\]
Incidence and tangency on the infinite leaves give $|F_j(Y_j)|+|F'_j(Y_j)|=O(e^{-\kappa' m_j})$ by Lemma~\ref{mix}. On the inner half of the ball add to $Z$ the affine function
\begin{equation}\label{tune}
 -F_j(Y_j)+
 \big(T_j B_{j+1,Y}(a_{j+1},Y_{j+1})-F'_j(Y_j)\big)(Y-Y_j).
\end{equation}
Cut this off smoothly inside the ball. For every fixed derivative order $r$ the change costs at most $C_r\exp(C_r N^{3/5}-\kappa''N^{13/20})$. These bounds are summable over all contacts and their sum tends to zero with $N_*$, since only polynomially many are used at each scale. The same holds after inversion on the reserved inverse neighbourhoods by the chain rule and uniform invertibility. The resulting map is a smooth diffeomorphism, since it is $C^1$ close to $f$. It agrees to all orders with $f$ on the horseshoe. This also explains why no fixed share of the itinerary has to be spent on the addresses.

\subsection*{The whole disc}
Use coordinates $(a',Y)$ at visit $j$, where the physical point is $(A_j(a',Y),Y)$. The next visit has coordinates $(a'',Y')$. With $Z$ now including \eqref{tune} the equations are
\begin{equation}\label{transition}
 a''=X(A_j(a',Y),Y),\qquad B_{j+1}(a'',Y')=Z(A_j(a',Y),Y).
\end{equation}
At the centre the partial derivative $Y'_Y$ at fixed $a'$ is $T_j$. Choose a fixed large constant $C_0$ and take
\[
 r_{j+1}=C_0 T_j r_j,\qquad
 |a'-a_j|\le r_j/T_{j-1},\qquad |Y-Y_j|\le r_j .
\]
For any fixed large $L$, take $r_1>0$ so small that $r_j\le\exp(-L n_j)$ for all $j$. Indeed \eqref{reserve} gives $r_j\le\exp(-c''N\eta_N)$ eventually at scale $N$, since $n_j=O(N^{17/20})$ and there are $O(N^{3/10})$ visits up to this scale. This choice is made separately for each disc.
They are well within the cutoff cores. To see that the next word is defined, subtract $B_{j+1}(a'',Y_{j+1})$ from the right side of \eqref{transition}. Its absolute value is at most
\[
 C W_jr_j/T_{j-1}+C H_{j+1} T_j r_j+C r_j^2 .
\]
Here \eqref{width} gives the uniform ratio between the supremum and infimum of $|B_{j+1,Y}|$. Division by $H_{j+1}$, monotonicity and the interior height margin give a unique solution with $|Y'-Y_{j+1}|\le C T_j r_j$, by \eqref{margin}. Also $|a''-a_{j+1}|\le C r_j$. Taking $C_0$ larger than the two fixed constants, these bounds put the image strictly inside the next rectangle. The choice of $L$ is uniform since all inverse widths and $1/T_j$ are at most exponential in $n_j$.

Both initial rectangles pull back to neighbourhoods of the same central point, one through the first forward stay and central map, the other through the first inverse stay. Choose a small open disc with closure in their intersection. Through the intervening stays the two-end estimate of Lemma~\ref{mix} bounds displacements by a constant times the errors at the two ends. Thus diameters tend to zero in both directions. The discs are wandering. Indeed, if a fixed nonzero translate met a disc, its late forward images and the same translates would meet and shrink, forcing every accumulation point to have that period. The inserted words preclude this. Two different discs cannot have intersecting translates either, since subsequent visits to the gap would have to coincide and the contact balls are disjoint.

\subsection*{Growth in every direction}
Let $M_j$ be the derivative of \eqref{transition} at any point of the rectangle and $S_j=\operatorname{diag}(1/T_{j-1},1)$. We have
\begin{equation}\label{dom}
 L_j:=T_j^{-1} S_{j+1}^{-1}M_jS_j=
       \begin{pmatrix}o(1)&O(1)\\o(1)&1+o(1)\end{pmatrix}
\end{equation}
uniformly there. Indeed the first row of $M_j$ is $(O(W_j),O(1))$ and its lower left entry is $O(W_j/H_{j+1})$. Apply \eqref{margin}. For the lower right entry the implicit derivative equals $T_j$ at the centre. The variation is bounded by $e^{C n_j}r_j$ by two implicit differentiations, using uniform second derivatives and $H_{j+1}^{-1},1/T_{j-1}\le e^{C' n_j}$. Increase $L$ so this is $o(T_j)$.

The cone $|v_1|\le K|v_2|$ with $K$ larger than twice the upper right bound plus two is mapped strictly inside itself for large $N_*$. The second component there is multiplied by $1+o(1)$. Thus the product of the $L_j$ through $j=p$ has norm between $\exp(-O(p))$ and $\exp(O(p))$. At each initial point there is also a line giving the complementary rate. To see this, take a terminal horizontal line and pull it back, letting the terminal index tend to infinity along a converging subsequence of initial lines. The limit line and each of its forward images lie outside the open cone by strict invariance. After one step the image of the vertical vector lies in a smaller cone, so the angle stays bounded below. The determinant formula gives the complementary rate on the line. Every vector off it follows the larger rate up to $o(1)$ in normalized logarithms, by the same angle bound and the norm upper bound.

Indeed, on returning to physical coordinates, the end changes and their inverses cost $O(n_{p+1})$ in log norm by \eqref{width}. The initial change is fixed. For $P_p=\sum_{j\le p}(n_j+1)$ the normalized top logarithm through these transitions is therefore
\[
 P_p^{-1}\sum_{j\le p}\log T_j+o(1)
   =L_{s,P_p}^++o(1)
\]
by \eqref{reserve}. The determinant and tracking give the smaller rate. Moving either endpoint by $O(n_{p+1})$ steps costs $o(1)$ after normalization since $n_{p+1}/P_p\to0$ on each disc. This covers all intervening times. The one-line assertion transports by the same end changes, using the determinant in scaled coordinates before transporting back. This proves Theorem~\ref{track} apart from the capture assertion.

\subsection*{Realizing continua}
\begin{proof}[Completion of Theorem~\ref{whole}]\pr{whole}
In each prescribed continuum take a sequence of targets visiting every neighbourhood of every point infinitely often, with successive distances tending to zero. Use finite $1/l$-nets and join points by finite $1/l$-chains, possible by connectedness. Use a convex metric for weak convergence, such as a summable weighted sum of differences of test integrals, together with ordinary distance for the rates. For each target $(\nu,(\ell_s,J_s-\ell_s)_s)$ take a long segment of a periodic orbit on the paired full shift approximating $\nu$ and set $e_{s,i}=\ell_s-J_s/2$ on this segment. These numbers belong to $[0,\chi/8]$ by the potential bounds. The periodic approximation follows by taking a finite convex combination of long block averages for finitely many tests, rounding the proportions and concatenating the blocks cyclically. The boundary error is small by uniform continuity and agreement on large windows.

Make the approximation errors tend to zero. Choose all periods first. Repeat each segment for a multiple of its period so long that the next period divided by the elapsed time tends to zero. Also require the first $l$ averaging procedures to give mass less than $1/l$ to the preceding times at the end of stage $l$. Here enumerate ordinary Ces\`aro averages and their finite iterations, and the means with weights $1/i,1/(i\log i),1/(i\log i\log\log i),\ldots$ starting sufficiently late, normalized by their partial sums. Each is a positive average losing every fixed prefix, whose weight on that prefix is nonincreasing after it.

The resulting reference histories have mean transition error tending to zero since only the joins can fail. At every late time the ordinary averages are within $o(1)$ of the current target, by the preceding hold, the vanishing steps and the negligible incomplete period. This includes the two sums defining $L^\pm_{s,n}$, so \eqref{histcond} holds. Higher Ces\`aro averages give the same limits with $o(1)$ difference by the hold condition. For the logarithmic weights, first replace the raw observations by the constant target on each segment. The error in cumulative sums is $o(n)$ on each test, hence negligible for each decreasing weight by summation by parts. The weighted target itself follows the current one by the hold condition. Apply Theorem~\ref{track} and the same summation by parts to its mean tracking error. All estimates transfer uniformly on the corresponding disc.
\end{proof}

\section{Capture of the same disc in both directions}\label{capture}
\begin{proof}[Proof of Theorem~\ref{cl}]\pr{cl}
Reserve infinitely many of the balls of Lemma~\ref{tree} from the outset, for example by using only even indices in the preceding construction. Every reserved tip is still a tangency. All its incoming and outgoing addresses lie on unchanged branches.

It suffices first to take a prescribed joint tuple with $J_s<0$ in both directions. General tuples are limits of these by convex combination with a tuple over $\rho$. As before shift its law by $f\times\Id$. In each direction denote the integrals of the negative stable potential and the unstable potential by $v_s,u_s>0$, respectively, so $v_s/u_s>1$. We need two cycles with the same ordered lengths, since independent approximations of the marginals could destroy the coupling.

\subsection*{How the first strip accepts a whole interval}
Choose $1<k_0<\min(2,v_+/u_+,v_-/u_-)$. We claim there are $q$ positive lengths $\nu_i$ and nonnegative numbers $z_i,y_i$, indexed modulo $q$, with $\nu_0=1$, $z_0=0$, all other exponents strictly positive, and
\begin{align}
 y_{i+1}+\nu_{i+1}&<\min\{k_0\nu_i+z_i,2y_i\},\nonumber\\
 z_{i+1}&<\min\{y_i,k_0\nu_i+z_i\},\qquad
 y_i<y_{i+1}+\nu_{i+1}. \label{cycle}
\end{align}
The meaning of $z_0=0$ is that the initial abscissa need not be close to the periodic one.

Take $1<R<(2k_0+1)/(k_0+2)$, $q$ large and
\[
 c_1=(R^{q-1}-1/2)^{-1}<k_0,\quad
 c_i=R^{i-1}c_1\ (1\le i\le q),\qquad
 y_{i-1}=c_i/2,\quad \nu_i=c_i-y_i\ (1\le i\le q),
\]
with $y_q=y_0$. Then $\nu_q=1$ and $k_0\nu_i+y_{i-1}>c_{i+1}$ for $1\le i<q$ by the bound on $R$. Take $z_i$ just below $y_{i-1}$ for these $i$. At $i=0$ use $k_0>c_1$. Increase all $y_i$ equally by a sufficiently small amount, keeping the lengths fixed. This gives every strict inequality in \eqref{cycle}.

\subsection*{The periodic orbits}
Use $q$ distinct reserved contacts per direction. For a large integer $m$, take paired words of lengths $\lfloor\nu_i m\rfloor$ tending in statistics to the desired joint law in every block, with $\lfloor\sqrt m\rfloor$ prescribed symbols at both ends as in Section~\ref{words}. In each row the cyclic equations $a_{i+1}=X(A_i(a_i,Y_i),Y_i)$ are contracting in the vector of entry abscissas by Lemma~\ref{mix}, hence give centres. Correct the values and derivatives as in \eqref{tune}, now using
\[
 T_i=\zeta_i\exp\big(u_s m(y_i-y_{i+1})\big),\qquad |\zeta_i|\le1/4.
\]
The change in physical slope tends to zero exponentially by the last inequality in \eqref{cycle}. The address errors decay exponentially in $\sqrt m$, and the balls are fixed during this limit.

Use the rectangles in mixed coordinates of respective half-widths
\[
 r_i^a=\exp(-u_s m z_i),\qquad r_i^Y=\exp(-u_s m y_i).
\]
At $i=0$ take the whole fixed enlarged input interval in $a$, with a constant scaling and with the periodic input in its interior. All corresponding exit points lie in the cores since $W_i=\exp(-v_s\nu_i m+o(m))$. Also $H_i=\exp(-u_s\nu_i m+o(m))$. In these scaled coordinates the transition has derivative uniformly
\begin{equation}\label{diag}
 \begin{pmatrix}o(1)&o(1)\\o(1)&\zeta_i+o(1)\end{pmatrix}.
\end{equation}
Here are the details at the wide entrance. The error in the first output coordinate is $O(W_i r_i^a+r_i^Y)$. At fixed next height the error in the second equation, apart from the prescribed linear term, is $O(W_i r_i^a+(r_i^Y)^2)$. By \eqref{cycle} these are exponentially smaller than $r_{i+1}^a$ and $H_{i+1}r_{i+1}^Y$, respectively. The ratio of $B_{i+1,Y}$ at the centre and at the running arguments tends uniformly to one for height differences $O(r_{i+1}^Y)$, since the first output error is exponentially small as well. Thus the implicit solution lies in the interior by monotonicity. Differentiating gives the same scaled bounds. In particular, varying $a$ changes the height derivative of the numerator at fixed target by at most $C_\eta W_i^{1-\eta}r_i^a$, and varying the target height adds at most $C_\eta H_{i+1}^{1-\eta}r_{i+1}^Y$. These bounds and the ratio assertion follow by interpolation of $A_{i,a},B_{i+1,Y}$ between their suprema and uniform bounds of arbitrarily high fixed order from the differentiated contraction equations. For instance a derivative of a function bounded by $W$ with bounded $l$th derivatives is $O(W^{1-1/l})$ on the smaller chart, by finite differences at scale $W^{1/l}$. Take $\eta$ smaller than all the fixed exponential margins, also using $y_i>0$ for the target-height term. This proves \eqref{diag}.

The rectangles map strictly inside the successive ones with contracting scaled derivatives. Their cycle is a sink in the given direction. Its period $P=\sum_i(\lfloor\nu_i m\rfloor+1)$ is least since the separate contact balls are visited once each. Fix all $\zeta_i=1/4$ except $\zeta_0$. At its two endpoints the period traces tend to $\pm4^{-q}$. The normalized log determinant tends to $J_s<0$. At an intermediate trace zero the top rate tends to $J_s/2$, and at the positive endpoint to zero. Continuity of spectral radius gives any prescribed intervening limiting rate. The rate of the other eigenvalue follows by the determinant. The centres and hence paired statistics have stayed fixed.

\subsection*{Entrance from the original disc}
Truncate both rows of a disc just after their $j$th stay, at a common late dyadic scale $N$ (take the last block before $2N$). Up to the departures leave the entire old itinerary alone. From the departure use a bridge of length $\lfloor N^{13/20}\rfloor$ consisting of the first $\lfloor N^{13/20}\rfloor$ symbols of the old next stay, followed immediately by word 0 of the corresponding cycle, with final height $Y_0$. This is one admissible concatenation on the full shift. At the departing centre a constant shift of the outgoing height of size $O(e^{-c' N^{13/20}})$ suffices by the common prefix. The change tends smoothly to zero on the available radius $\exp(-C N^{3/5})$. Choose $m=\lfloor N^{9/10}\rfloor$.

The centre has the required height at the end of word 0, and its incoming abscissa there is allowed to range over the whole interval. The entire disc enters the trapping rectangle. Indeed the old physical error on departure is $O(e^{-c N\eta_N})$ by \eqref{transition} and \eqref{margin}, and transport through the bridge and first word costs at most $\exp(O(N^{13/20}+m))$. The same estimate ensures the prescribed branches are followed, using the slightly enlarged strip charts and the interior endpoint margins. The input of word 0 lies away from the outside of the enlarged interval. The fixed periodic entry abscissas are separated from that outside boundary as well. No earlier visit meets the new supports.

Both wings enter word 0 with the same time offset in the two rows of Figure~\ref{fig}. Therefore the full disc has a single pair of asymptotic phases. Its paired measure converges to the desired approximation, with the original shift undone. Singular rates in a hyperbolic periodic basin tend to the periodic rates: for the period derivative along the orbit the matrices converge to the limiting period matrix. An adapted norm gives the upper bound by its log spectral radius plus arbitrary slack. A strict spectral gap gives the reverse bound by an invariant cone on a late tail, and in the equal-modulus case the determinant gives it. A finite prefix does not affect the rates.

The estimates hold for the closed subdiscs chosen at the outset, so capture and the phases persist under small perturbations. Treat finitely many discs at once with disjoint reserved tips and independently large truncations. Applying this to increasing finite lists, with errors tending to zero, proves the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gen}]\pr{gen}
The space of probability and rate tuples has a countable base. For a basic open set $O$ and integer $p$, let $G(O,p)$ be the open subset of $\U$ with a sink and a source of the same period greater than $p$, and an open common basin piece with phases whose tuple lies in $O$. Openness follows from hyperbolic continuation and entrance into the two local basins. At every $f$ where $\K$ meets $O$, Theorems~\ref{whole} and \ref{cl} put $f$ in $\overline{G(O,p)}$, since the first change preserves the horseshoe data. Avoid the countably many boundaries of these open sets. This gives every tuple of $\K$ as an observable limit with the asserted periods.

For the converse take shrinking neighbourhoods of an observable tuple and choose area-typical witnesses in each, with cluster observations tending to it. If its top rate in one direction is positive then, for large indices, the witnesses have upper exponent uniformly positive. By \cite[Theorem~1]{B} their corresponding marginals are ergodic SRB measures of entropy bounded below by a positive constant. Pass to a subsequence with converging entropies. Corollary~1.6 of \cite{BCS} for the constant sequence of maps gives an ergodic component of the limiting marginal with positive exponent and unstable dimension one. This is impossible on our horseshoe: after reducing $\U$, expansion in either time direction on its unstable bundle has exponent strictly larger than $\log k$. This follows from the strict inequalities at $f_0$ by continuity. Invariance and the sum constraints are closed, which completes the converse.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ent}]\pr{ent}
On the full shift take Bernoulli probabilities varying along a short line through the uniform vector. At the initial map the mean log Jacobian changes sign along a suitable such line by the $\delta_i$, and the entropy everywhere on the line can be kept above $H$. The sign change persists in the chosen open set, taking the raise and subsequent neighbourhood small. Thus for every map in it a Bernoulli probability $\mu$ with $h_\mu>H$ has mean log Jacobian zero. Its product with itself gives a tuple with all rates zero in \eqref{K}. Use its singleton and the entire $\K$ in Theorem~\ref{whole}. The generic assertion follows by projection from Theorem~\ref{gen}. Lemma~\ref{small} gives the simultaneous neighbourhood bound. A smooth diffeomorphism can send a subdisc to a disc occupying area $>1-\eps$ by dilation in a plane chart of the sphere. Conjugacy preserves the essential exponents since null sets correspond and the derivative cost at the two endpoints is bounded.
\end{proof}

\section{Historic behaviour with both marginal averages fixed}\label{joint}
A joint observation can have nearly the largest possible order of pointwise emergence even when neither individual orbit has divergent averages. For a compact set $C$ of probabilities let $N_p(C,r)$ be its covering number for Wasserstein distance $W_p$, $1\le p<\infty$. Its lower order is
\[
 \liminf_{r\downarrow0}\frac{\log\log\max\{3,N_p(C,r)\}}{\log(1/r)} .
\]
Use the empirical cluster set for pointwise emergence. On a compact four-dimensional manifold the upper order is at most four. Indeed project to an $r$-net of $O(r^{-4})$ sites and round masses to multiples of $1/L$, with $L$ of order $r^{-4-p}$. The rounded mass moved is $O(r^p)$ and there are at most $(L+1)^{O(r^{-4})}$ choices.

\begin{theorem}\label{couple}
For any $\delta>0$ the examples of Theorem~\ref{ent} can be chosen so that $g\times g^{-1}$ has an open set $D\times D$ on which every point has the following properties.
\begin{enumerate}\setlength\itemsep{1pt}
\item Both marginal empirical measures converge to the same hyperbolic Bernoulli measure of entropy $\log k>H$. All four singular rates tend to zero.
\item The joint empirical limit set has lower order at least $4-\delta$ for every finite $p$. Every joint limit has entropy at least $2\log k-\delta$.
\end{enumerate}
In particular the supremum of these lower orders is four even with convergent marginals and vanishing rates. The same assertions hold on the diagonal of this open set.
\end{theorem}

\begin{proof}\pr{couple}
Take the raised model itself before moving the contacts. Its branches are still affine. In either direction identify the horseshoe with the full shift in the direction of observation, using the reversed code in backward time. Both uniform Bernoulli probabilities correspond to the same $\mu$ with mean log Jacobian zero. The paired shift has alphabet of size $k^2$.

For $n\ge2$ write a paired word as $(v,w)$ with $v,w$ of length $n$. Start with the uniform table $k^{-2n}$. Partition $k-1$ letters into pairs. Fix all interior letters, and choose a pair at each of the four endpoints $v_1,v_n,w_1,w_n$. On the resulting group of sixteen cells let $\psi$ be the product of the four alternating signs within the chosen pairs, multiplied by a free sign for that group. Set it to zero on cells outside these groups. Replace the table by
\[
 k^{-2n}(1+a\psi),\qquad 0<a<1/2.
\]
Summing over any one endpoint cancels the change. In particular both length-$n$ marginals are uniform and every proper prefix and suffix of the paired word is uniform. Concatenate independent blocks of this law on the whole integer line and average over the $n$ phases. The resulting invariant law has both required Bernoulli marginals. Its paired $n$-word table is precisely
\[
 k^{-2n}(1+a\psi/n).
\]
Indeed a window crossing a boundary sees independent proper end pieces. Only one phase sees the complete block. Its entropy per step is at least $2\log k-\log(1+a)/n$, by the largest cell probability of an independent block and by conditioning on the phase.

Let $C$ be the closed convex hull of these laws for all large $n$ and all sign choices. Every member has entropy at least $2\log k-\delta$ by concavity and upper semicontinuity of entropy on the full shift, also immediate from the infimum of the normalized block entropies. The marginals stay fixed. Realize $C$ with the four zero rates by Theorem~\ref{whole}. Its conclusion holds on $D\times D$ for the product map since the two images of $D$ shrink in their respective directions. In particular replacing the second starting point by any other point of the disc makes a vanishing error in the paired averages.

There are $b_n=k^{2(n-2)}((k-1)/2)^4$ independent signs. Choose $\exp(c b_n)$ sign strings differing in at least $b_n/4$ positions by greedily discarding Hamming balls of that radius. Each discarded ball has at most $(4/3)^{b_n}3^{b_n/4}$ elements by weighting by $3^{-j}$ at distance $j$. The corresponding central length-$n$ word distributions have pairwise total variation at least $c_k a/n$. Distinct central cylinders in the product are separated by at least $c_0\exp(-\theta\lceil n/2\rceil)$, where
\[
 \theta=\max\{\log\sig,\max_i(-\log\la_i)\}.
\]
This follows by the first differing symbol in either coordinate and the positive gaps of the affine intervals. Every coupling must move at least the total variation across these cylinders. Thus $W_p\ge W_1$ gives a packing at distance $c_1\exp(-\theta\lceil n/2\rceil)/n$. Consecutive logarithmic scales have ratio tending to one, so the lower order is at least $4\log k/\theta$. Take the original ratios sufficiently close to $1/k$.
\end{proof}

The product map exhibits divergence on an open subset of a four-dimensional manifold. Its special product form does not give persistence under arbitrary perturbations of that manifold.

\section{What the construction decides about persistence}\label{persist}
Let $B(f)$ be the union of the basins of all hyperbolic sinks, in any dimension, and put $b(f)=m(B(f))$. Use any one of the full $C^r$ topologies, $1\le r\le\infty$, and define
\[
 d(f)=\inf_{\mathcal O\ni f}\ \sup_{g\in\mathcal O} b(g)-b(f)
\]
with the subtraction outside the supremum. This number measures the area available for capture under arbitrarily small changes of the map.

\begin{theorem}\label{budget}
Suppose measurable sets $A_i$ outside $B(f)$ have the following property. Every finite subcollection can be put, up to arbitrarily small loss in volume, inside $B(g)$ for one $g$ arbitrarily close to $f$. Then
\[
 m\left(\bigcup_{i\ge1}\bigcup_{j\in\mathbb Z}f^j A_i\right)\le d(f).
\]
At every continuity point of $b$, the right side tends uniformly to zero over shrinking neighbourhoods. In particular on the open set of Theorem~\ref{ent}, near a residual set of maps the total area covered by \emph{all} the simultaneous discs of Theorem~\ref{cl} and all their iterates tends to zero. The inverse bound holds as well.
\end{theorem}
\begin{proof}\pr{budget}
For measurable $A$ and fixed $j$, $g^j A\to f^j A$ in measure as $g\to f$, by continuous approximation to the indicator and uniform bounds on the Jacobians for this fixed time. Since $B(g)$ is invariant, the capture property extends to every finite union of the indicated translates. Every compact subset of $B(f)$ stays in $B(g)$ by continuation and a finite cover by local entrance conditions. Exhaust $B(f)$ from within and add the volume of the finite union, disjoint from $B(f)$. Take the supremum over $g$ in each neighbourhood and then exhaust the countable union. This proves the bound and also lower semicontinuity of $b$. A bounded lower semicontinuous function on a Baire metric space has a residual set of continuity points. On a neighbourhood where the oscillation of $b$ is less than $\delta$, every $d$ is at most $\delta$. The discs avoid sink basins since the limit sets contain the horseshoe. Apply Theorem~\ref{cl}.
\end{proof}

The assertions of Theorem~\ref{gen} and Theorem~\ref{budget} are compatible. Every fixed precision may have its own positive area. A single disc with a prescribed nontrivial continuum concerns all precisions at the same initial points.

To see the remaining quantifier, fix a continuous function $\varphi$, numbers $a<b$ and a positive constant $c$. Write $P_{k,N}(g)$ for the volume witnessing $k$ successive pairs of averages below $a$ and above $b$, in increasing order through time $N$. A nonempty open set $\mathcal O$ has the corresponding residual oscillation on volume at least $c$ if in every nonempty open $\mathcal V\subset\mathcal O$ and for every $k$ one can achieve $P_{k,N}(g)>c$ at some $g\in\mathcal V$ and finite $N$. This follows by lower semicontinuity and countable intersection. Conversely a residual lower bound gives this test after decreasing $c$. Theorem~\ref{budget} rules out obtaining this uniform bound from the jointly capturable domains alone, even when arbitrarily many of them are used. It does not control the other initial points.

\begin{question}
In the full space of diffeomorphisms of a closed manifold, can such a fixed observable, gap and positive volume persist on a residual subset of a nonempty open set for any $C^r$ topology, $1\le r\le\infty$?
\end{question}

\end{document}